\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{microtype,fancyhdr}
\usepackage{enumitem,xcolor}
\usepackage[colorlinks,linkcolor=red!72!black,citecolor=red!72!black,urlcolor=red!72!black]{hyperref}

\hypersetup{pdfauthor={Luis V. Dieulefait and Nuno Freitas},
 pdfsubject={Automorphy lifting over CM and totally real fields},
 pdfkeywords={Galois representations, automorphy lifting, trianguline variety, patched eigenvariety},
 pdftitle={Automorphy lifting for regular de Rham representations}}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\F}{\mathbf{F}}

\newcommand{\A}{\mathbf{A}}

\newcommand{\bQ}{\overline{\mathbf{Q}}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\unr}{\operatorname{unr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rb}{\bar r}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fX}{\mathfrak{X}}
\newcommand{\bU}{\mathbb{U}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\shift}{\jmath}
\title{Automorphy lifting for regular de Rham representations}
\author{Luis V. Dieulefait \qquad Nuno Freitas}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\Large\bfseries \@title\par}
    \vspace{.9em}
    {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\begin{abstract}
Let $\ell$ be an odd prime and $F$ a CM or totally real field
with $\zeta_\ell\notin F$. We prove that a finitely ramified
polarized $\ell$-adic representation of $G_F$, regular de Rham
above $\ell$, is automorphic if its residual pair is automorphic
and its residual image on $G_{F(\zeta_\ell)}$ is adequate.
We allow nonzero monodromy in arbitrary dimension, both for the
given representation and for the automorphic lift of its reduction.
The proof constructs families of triangulations through semistable
points and uses classicality on a patched eigenvariety.
\end{abstract}

\begingroup\small
\par\endgroup

\section{Introduction}

Let $\ell$ be an odd prime. The automorphy lifting theorem of
Barnet-Lamb, Gee, Geraghty and Taylor \cite[Theorem~4.2.1]{BLGGT}
requires potential diagonalizability above $\ell$ and an ordinary
or potentially diagonalizable automorphic lift of the residual pair.
By \cite[Theorem~1.1]{DF}, potential diagonalizability is equivalent
to potential crystallinity. We allow nonzero monodromy on both
sides of the congruence.

Write $G_F$ for the absolute Galois group of $F$. Fix an isomorphism
$\iota:\bQ_\ell\simeq\mathbf C$ and let $\eps_\ell$ be the cyclotomic
character. We use the conventions of \cite[\S2.1]{BLGGT} for
polarizations. In a pair $(r,\mu)$, $r:G_F\to\GL_n(\bQ_\ell)$
has dimension $n\ge1$ and the multiplier $\mu$ is a character of
$G_{F^+}$, where $F^+=F$ for $F$ totally real.
All representations are continuous. We call $r$ \emph{regular de Rham}
above $\ell$ if at each $v\mid\ell$ it is de Rham with distinct
Hodge--Tate weights for each embedding $F_v\hookrightarrow\bQ_\ell$.

A pair $(r,\mu)$ is \emph{automorphic} if it is isomorphic to
\[
  (r_{\ell,\iota}(\pi),r_{\ell,\iota}(\chi)\eps_\ell^{1-n})
\]
for a regular algebraic cuspidal polarized pair $(\pi,\chi)$ on
$\GL_n(\A_F)$. A residual pair is automorphic if it is the reduction
of such a pair. We take semisimplifications globally and retain the
actual restrictions of $\rb$ in local lifting problems.

\begin{thm}\label{thm:main}
Let $F$ be a CM or totally real field with $\zeta_\ell\notin F$.
Let $(r,\mu)$ be a finitely ramified polarized representation of
$G_F$, regular de Rham above $\ell$. If $(\rb,\bar\mu)$ is
automorphic and $\rb(G_{F(\zeta_\ell)})$ is adequate, then
$(r,\mu)$ is automorphic.
\end{thm}

\begin{rem}\label{rem:hyp}
Adequacy \cite[Definition~2.3]{Tho12} implies absolute irreducibility
and $\ell\nmid n$. For $\ell>2n+1$, absolute irreducibility of
$\rb|_{G_{F(\zeta_\ell)}}$ suffices \cite[Theorem~9]{GHTT}.

The pair $(r,\mu)$ is automatically totally odd. At each real place
of $F^+$ scale the pairings for $r$ and an automorphic lift to be
integral with nonzero reduction. By absolute irreducibility their
reductions are perfect and proportional. Since $\ell$ is odd, the
two pairings have the same symmetry. The automorphic lift is
totally odd by \cite[Theorem~2.1.1]{BLGGT}.
\end{rem}

In dimension two over a totally real field we use the determinant
pairing and normalize $\rho_f$ for a Hilbert eigenform $f$ as above.

\begin{cor}\label{cor:two}
Let $F$ be totally real and $\rho:G_F\to\GL_2(\bQ_\ell)$ finitely
ramified and regular de Rham above $\ell$. Suppose that
$\bar\rho(G_{F(\zeta_\ell)})$ is adequate and
$\bar\rho\simeq\bar\rho_f$ for a cuspidal Hilbert eigenform $f$
of paritious weight with all weights at least two.
Then $\rho\simeq r_{\ell,\iota}(\pi)$ for a regular algebraic
cuspidal automorphic representation $\pi$ of $\GL_2(\A_F)$.
\end{cor}

The level at $\ell$ is arbitrary and the weights of $f$ need not
match those of $\rho$. For $\ell\ge7$ absolute irreducibility over
$F(\zeta_\ell)$ suffices. For $\ell=3,5$ see Remark~\ref{rem:two}.

\subsection*{Outline of the proof}
Soluble base change and twisting reduce the problem to a definite
unitary group with $r$ semistable above $\ell$. Density of algebraic
vectors gives a crystalline automorphic lift of the residual pair.
By \cite[Theorem~1.1]{DF} and \cite[Theorem~5.2.1]{BG} we obtain
full crystalline support in the patching construction of Breuil,
Hellmann and Schraen \cite{BHS1,BHS2}.

To pass to nonzero monodromy we take two limits. First we perturb
Frobenius and the filtration at fixed weights and monodromy.
Through each resulting triangulation we construct a disc of varying
weights. A cup product determines the variation along each Jordan
block. Crystalline points on the disc give a Jacquet eigenvector
at its centre, where exterior powers imply classicality. Closedness
of the Iwahori support at the original weights then gives the
result for $r$.

\section{Reduction to a unitary group}\label{sec:red}

Keep the hypotheses of Theorem~\ref{thm:main} and fix an automorphic
lift $(r',\mu')$ of $(\rb,\bar\mu)$. We enlarge coefficients as needed.

\begin{lem}\label{lem:red}
It suffices to prove Theorem~\ref{thm:main} under the following
additional assumptions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F=F^+F_0$ with $F_0$ imaginary quadratic, $[F^+:\Q]$ even
and $F/F^+$ unramified at finite places.
\item A finite set $S$ of places of $F^+$, all split in $F$, contains
the places above $\ell$ and all finite places below the ramification
of $r$ and $r'$.
\item $\mu=\mu'=\nu:=\eps_\ell^{1-n}\delta_{F/F^+}^{\,n}$, where
$\delta_{F/F^+}$ is the quadratic character of $F/F^+$.
\item $r$ is semistable above $\ell$.
\end{enumerate}
\end{lem}

\begin{proof}
We use \cite[Lemmas~2.2.1 and~2.2.2]{BLGGT} for twisting and soluble
base change. Choose $F_0$ imaginary quadratic, split at $\ell$ and
disjoint from the Galois closure over $\Q$ of the field cut out by
$(\rb,\bar\eps_\ell)$ over $F$. Then $M=FF_0=M^+F_0$
is split over $M^+$ above $\ell$, $\zeta_\ell\notin M$ and
$\rb(G_{M(\zeta_\ell)})=\rb(G_{F(\zeta_\ell)})$. In particular
$r$ and $r'$ remain irreducible.

If $F$ is CM, restrict both multipliers to $G_{M^+}$. If $F$ is
totally real, put $\delta=\delta_{M/F}$ and replace the multipliers
by $\mu\delta^a,\mu'\delta^a$, choosing $a\in\{0,1\}$ so that
$(-1)^a\mu(c_v)=-1$ at every real place. The signs are constant
by total oddness and agree by congruence. The polarization
identities on $G_M$ are unchanged since $\delta|_{G_M}=1$.

In the totally real case, cyclic base change
\cite[Chapter~3, \S4]{AC} preserves cuspidality by irreducibility
on $G_M$, and $\delta$ is trivial on norms. Conversely, a cuspidal
representation giving $r|_{G_M}$ is Galois invariant by strong
multiplicity one. Its cuspidal descent $\pi_0$ is regular algebraic
by compatibility at infinity. Let $\chi_0$ correspond to
$\mu\eps_\ell^{n-1}$, de Rham by the polarization.
Since $\pi_0^\vee\otimes(\chi_0\circ\det)$ has the same base change
as $\pi_0$, the latter is polarized by $\chi_0$ or $\chi_0\delta$.
Its Galois representation therefore exists and agrees with $r$
on $G_M$. By Schur's lemma a twist by $\delta$ if necessary gives
$r$, and strong multiplicity one gives the polarization by $\chi_0$.

Replace $F$ by $M$. For each of the congruent, totally even
de Rham characters $\xi=\nu/\mu$ and $\xi'=\nu/\mu'$ apply
\cite[Lemma~A.2.5(1)]{BLGGT}. For $\xi$ prescribe $\xi$ on
inertia at one place of each pair above $\ell$ and $1$ at the
other. The resulting algebraic character $\theta$ satisfies
$\theta\theta^c=\xi|_{G_F}$, so its transfer is $\xi$ by evaluation
at complex conjugation. Define $\theta'$ similarly. The Teichm\"uller
lift of $\bar\theta/\bar\theta'$ has trivial transfer, so multiplying
$\theta'$ by it makes the twists congruent and gives \textup{(iii)}.
Twisting preserves adequacy. Indeed the joint image maps to either
image with central kernel of order prime to $\ell$, so inflation
identifies the adjoint cohomology and scalars preserve the span of
semisimple elements.

Let $T$ consist of $\ell$ and the rational primes below ramification
of $F_0$ or either twist. By \cite[Lemma~A.2.1]{BLGGT} choose a
totally real soluble Galois extension $E/\Q$ disjoint from the
Galois closure of the field cut out over $F$ by the new
$(\rb,\bar\eps_\ell)$. For $p\in T\setminus\{\ell\}$ prescribe a
completion of $F_0$ above $p$. At $\ell$ prescribe a finite
Galois extension of $\Q_\ell$ containing all $F_w$ for $w\mid\ell$
over which the twisted $r$ is semistable for every embedding
\cite[Theorem~5.19]{Ber1}.

Now $L=FE=L^+F_0$ with $L^+=F^+E$. Every place above $T$ splits
in $L/L^+$ and all other finite places are unramified. A prime
ramified in $F_0$ has local degree two in $E$, so $[L^+:\Q]$ is
even. Disjointness preserves the cyclotomic residual image and
excludes $\zeta_\ell$ from $L$. Since
$\delta_{F/F^+}|_{G_{L^+}}=\delta_{L/L^+}$, we may take $L$ and
the places above $T$.
\end{proof}

\section{Crystalline automorphic lifts}\label{sec:cris}

Assume \textup{(i)--(iii)} of Lemma~\ref{lem:red}. Let $E/\Q_\ell$
be sufficiently large with integers $\cO$ and residue field $\F$.
Use the unitary group $G$ of \cite[(4.1)]{ThoU}, compact at infinity
and unramified at finite places. Add to $S$ a split place $v_1$
unramified over an odd prime $p_1\ne\ell$. For $v\in S$ choose
$\tilde v$ above $v$, identify $G(F^+_v)$ with $\GL_n(F_{\tilde v})$
compatibly with integral models and write
$\rb_{\tilde v}=\rb|_{G_{F_{\tilde v}}}$. Put
\[
  \cK=\prod_{v\mid\ell}\GL_n(\cO_{F_{\tilde v}}),\qquad
  U^\ell=\prod_{v\nmid\ell}U_v .
\]
Take $U_v$ hyperspecial outside $S$ and principal congruence of
exponent $n+\operatorname{Sw}(\rb_{\tilde v})$ at $v\in S$ away
from $\ell$. Thus $U_{v_1}$ is torsion free and $U^\ell$ is
sufficiently small.

Let $\fm$ be the maximal spherical Hecke ideal defined by $\rb$ at split
places outside $S$ and put $A=\widehat S(U^\ell,E)_\fm$ as in
\cite[\S2.4]{BHS1}. We use two consequences of
\cite[Theorems~4.2, 4.4 and Corollary~4.3]{ThoU}.

Every automorphic lift of $(\rb,\bar\nu)$ with multiplier $\nu$
and unramified outside $S$ contributes to $A$. Its automorphic
representation is conjugate self-dual since $\delta_{F/F^+}$ is
trivial on norms, hence descends to $G$. Outside $S$ use
\cite[Theorem~2.1.1(2)]{BLGGT}. At $v\in S$ away from $\ell$
reduction preserves the Swan conductor since wild inertia has
finite image of order prime to $\ell$. The conductor exponent is
therefore at most $n+\operatorname{Sw}(\rb_{\tilde v})$, so local
genericity and \cite[Th\'eor\`eme~(5)]{JPSS}, with the correction
in \cite{Jac}, give $U_v$-invariants.

Conversely every automorphic representation contributing to $A$
has cuspidal base change. Its semisimple Galois representation
reduces to $\rb$ by Chebotarev, since the places of $F$ above inert
places have density zero. Noncuspidal base change would make it
reducible by the description after \cite[Corollary~4.3]{ThoU}.

\begin{prop}\label{prop:cris}
The pair $(\rb,\bar\nu)$ has an automorphic lift with multiplier
$\nu$ unramified outside $S$ and crystalline above $\ell$, with
automorphic representation unramified above $\ell$.
\end{prop}

\begin{proof}
The lift $r'$ gives $A\ne0$. Since the places above $\ell$ split
and $U_{v_1}$ is torsion free, the algebraic vectors are dense in
$A$ by \cite[Proposition~28]{Sor}. Hence $\Hom_\cK(W,A)\ne0$ for
some irreducible algebraic $W$. By \cite[(3.6)--(3.7)]{BHS2} we
obtain an automorphic representation of $G$ at level $U^\ell\cK$.
Its cuspidal base change is unramified above $\ell$, so
\cite[Theorem~2.1.1]{BLGGT} gives the required lift.
\end{proof}

\section{Semistable points of the trianguline variety}\label{sec:local}

Let $K/\Q_\ell$ be finite with residue degree $f$, uniformizer $\varpi$
and $q=\ell^f$. Fix a continuous residual representation
$\rb:G_K\to\GL_n(\F)$. Coefficient fields $E$ are enlarged freely. We
use the conventions of \cite[\S2]{BHS2}. Thus $z^h(x)$ denotes
$\prod_{\sigma:K\hookrightarrow E}\sigma(x)^{h_\sigma}$ and
$\unr(a)$ is the unramified character taking $\varpi$ to $a$.
We write $z=z^{(1,\ldots,1)}$ and $|x|_K=q^{-\ord_K(x)}$.
The cyclotomic character corresponds to $z|z|_K$ and has
Hodge--Tate weight $1$ in this section and the next. In particular
a weight $h$ corresponds to a filtration jump at $-h$. This
convention negates the Hodge--Tate numbers of \cite{BLGGT}.

Write $\cR$ for the Robba ring of $K$ with coefficients in $E$,
$D(V)=D_{\mathrm{rig}}(V)$ and $H^i$ for
$(\varphi,\Gamma_K)$-cohomology. The trianguline variety
$X^\square_{\mathrm{tri}}(\rb)$ is the Zariski closure of the locus
$U^\square_{\mathrm{tri}}(\rb)^{\mathrm{reg}}$ of framed lifts $V$
with a triangulation of regular parameter $\delta$ in the product
of the framed lifting space and the character space of $(K^\times)^n$
\cite[D\'efinition~2.4]{BHS1}. Here regularity excludes, for all
ordered ratios $\delta_i/\delta_j$ with $i\ne j$, the two exceptional
sets in \cite[Proposition~6.2.8]{KPX}. We impose no determinant
condition.

\subsection{Approximation by crystalline points}
Let $M$ be a family of $(\varphi,\Gamma_K)$-modules on a closed
disc with coordinate $s$ and write $M_0=M/sM$. Denote by
$\partial_M:H^1(M_0)\to H^2(M_0)$ the boundary map for the
extension of $M_0$ by itself given by $M/s^2M$.

\begin{lem}\label{lem:cup}
If $\partial_M$ is surjective, a class in $H^1(M_0)$ lifts to
$H^1(M)$ near $0$ if and only if it lies in $\ker\partial_M$.
\end{lem}

\begin{proof}
Put $C=H^2(M)$, finite over the disc algebra by
\cite[Theorems~4.4.3 and~4.4.5]{KPX}. The sequence for multiplication
by $s$ on the Herr complex identifies $\partial_M$ with the composite
\[
 H^1(M_0)\twoheadrightarrow C[s]\longrightarrow C/sC\simeq H^2(M_0),
\]
where the first map has kernel the image of $H^1(M)$ and the
second is reduction. Thus $C=C[s]+sC$, whence $sC=s^2C$.
Nakayama's lemma gives $sC=0$ near $0$, so the second map is an
isomorphism.
\end{proof}

\begin{lem}\label{lem:acc}
Let $V_\ast$ be a framed semistable lift of $\rb$ with weights
$h_{\sigma,1}>\cdots>h_{\sigma,n}$ at every $\sigma$.
Arbitrarily close to $V_\ast$, after extending coefficients, there
is a framed semistable lift $V$ of the same weights and monodromy
Jordan type with a triangulation $\delta_i=z^{h_i}\unr(\alpha_i)$
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item for $1\le j<n$, no other $j$ indices give the product
$\alpha_1\cdots\alpha_j$,
\item $(V,\delta)$ is the centre of an analytic disc of framed
triangulated lifts with crystalline points in
$U^\square_{\mathrm{tri}}(\rb)^{\mathrm{reg}}$ at $s=\ell^m$ for
all large $m$. Their labelled weights are strictly decreasing,
the refinement is noncritical and the Frobenius ratios avoid
$1,q,q^{-1}$.
\end{enumerate}
In particular such $V$ exist on each geometric component of the
semistable lifting space of these weights away from all the others.
\end{lem}

\begin{proof}
\emph{Choosing the flag.}
By \cite[Proposition~8.14 and Theorem~8.15]{HH} we can perturb
the filtered $(\varphi,N)$-module of $V_\ast$ in the open admissible
locus. Pull back to the space of matrices and flags and
extend the frame locally. Compactness of $G_K$ preserves integrality
and reduction after shrinking. For the last assertion, start off the
other components and stay in their complement.

Identify the $f$ factors over $K_0\otimes_{\Q_\ell}E$ by successive
Frobenius maps, with $K_0$ the maximal unramified subfield of $K$.
Keeping $N$ fixed, vary the last map $\Phi=\varphi^f$ in the linear
space $N\Phi=q\Phi N$. Simple spectrum is dense, since in a Jordan basis
we may take $\Phi$ diagonal with entries $\beta,q\beta,\ldots,q^{d-1}\beta$
on each block of length $d$, choosing $\beta$ independently.

Now $N$ sends a $\beta$-eigenline to the $\beta/q$-eigenline or to zero.
Order the strings consecutively, starting each at its line killed
by $N$. Multiply $\Phi$ on the $k$th string by $a^k$ for a single
$a$ near $1$. Outside finitely many choices this excludes ratios
$1,q,q^{-1}$ between strings and gives \textup{(i)}. Indeed among
products of $j$ eigenvalues the first $j$ minimize the exponent of
$a$. Equality fixes the number chosen from each string, and then
the initial segments uniquely minimize the exponent of $q$.

Transporting the first $j$ eigenlines to all factors gives a
$(\varphi,N)$-stable subobject $P_j$.
Perturb each filtration into the dense open cell opposite this flag,
so that
\[
 P_{j,\sigma}\oplus\Fil^{-h_{\sigma,j+1}}D_{\mathrm{dR},\sigma}
   =D_{\mathrm{dR},\sigma}\qquad(j<n).
\]
Thus $P_j$ has the first $j$ weights. By \cite[Theorem~A]{Ber2} and
\cite[Example~6.2.6(3)]{KPX} we get a triangulation $(D_i^0)_i$
of $D(V)$ as stated, with $\alpha_i$ the ordered eigenvalues of $\Phi$.

\emph{Choosing the characters.}
For $\eta=z^k|z|_K$ with all $k_\sigma\ge1$, the pairing
\cite[\S3.1, (61)]{Ding}
\[
  H^1(\cR(\eta))\times\Hom(K^\times,E)
       \xrightarrow{\ \cup\ } H^2(\cR(\eta))\simeq E
\]
is perfect. A class $x$ is crystalline precisely when
$x\cup\ord_K=0$. For the family $\eta\exp(s\psi)$ the boundary
is cup product with $\psi$ up to sign, since modulo $s^2$ the twist
$1+s\psi$ represents $\psi$ in $H^1(\cR)=\Hom(K^\times,E)$
\cite[Definitions~2.3.3, 2.3.10 and Construction~6.2.4]{KPX}.

Put $b=\ell-1$ and define $\psi:K^\times\to E$ by
$\psi(\varpi)=0$ and $\psi(u)=b\log_\ell(\operatorname{Nm}_{K/\Q_\ell}u)$
on units.
For $2\le i\le n$ put $\psi_i=\psi$ if $i$ begins a string.
Otherwise let $x_i$ be the class of
$(D_i^0/D_{i-2}^0)(\delta_i^{-1})$. Its parameter ratio is
$z^{h_{i-1}-h_i}|z|_K$ and its monodromy is nonzero. Thus
$x_i\cup\ord_K\ne0$, and we put
\[
  \psi_i=\psi-\frac{x_i\cup\psi}{x_i\cup\ord_K}\,\ord_K .
\]
This is the unique extension of $\psi|_{\cO_K^\times}$ annihilating
$x_i$. The $\psi_i$ are bounded and their common restriction to
units is nonzero. On a small closed disc put
\[
   \delta_{i,s}=\delta_i\exp\Bigl(s\sum_{j>i}\psi_j\Bigr).
\]
Thus $\delta_{i-1,s}/\delta_{i,s}=(\delta_{i-1}/\delta_i)\exp(s\psi_i)$.

\emph{Lifting the extensions.}
Start with $\cR(\delta_{1,s})$. Given a lift $D_{i-1,s}$ of
$D_{i-1}^0$, put $M=D_{i-1,s}(\delta_{i,s}^{-1})$. We lift the
class of $D_i^0(\delta_i^{-1})$ in $H^1(M_0)$.
By \cite[Proposition~6.2.8]{KPX} a graded piece indexed by $j<i$
has zero $H^2$ unless $\alpha_j/\alpha_i=q^{-1}$. If $i$ begins
a string, $H^2(M_0)=0$. Otherwise only $j=i-1$ contributes. By naturality
for the last quotient of $M$, projection onto $P=\cR(\delta_{i-1}/\delta_i)$ identifies
$\partial_M$, up to sign, with
\[
  H^1(M_0)\twoheadrightarrow H^1(P)
       \xrightarrow{\ \cup\,\psi_i\ } H^2(P)\simeq H^2(M_0).
\]
Indeed the kernel of the projection has zero $H^2$. The composite
is onto by perfectness and kills our class since its projection is
$x_i$. In both cases Lemma~\ref{lem:cup} gives the lift.

For a representing Herr cocycle $(a_\varphi,a_\gamma)$ adjoin $e$
fixed by the torsion of $\Gamma_K$, with $(\varphi-1)e=a_\varphi$
and $(\gamma-1)e=a_\gamma$ for a generator $\gamma$ of the procyclic
factor. The cocycle relation gives commutativity. On each closed
annulus of definition write $f(k)=\gamma^k a_\gamma$ for $k\in\Z_\ell$.
For integers $m\ge0$ we have
\[
  (\gamma^m-1)e=\sum_{0\le k<m} f(k).
\]
The sum extends continuously to $m\in\Z_\ell$. Indeed for $f$ of
period $\ell^h$ it is affine on each residue class modulo $\ell^h$.
The general case follows by uniform approximation by locally constant
functions, since the ultrametric inequality bounds the sums by
$\|f\|_\infty$. This gives the continuous action of $\Gamma_K$.
Twisting back gives $D_{i,s}$.

\emph{Crystalline specializations.}
Since $D_{n,0}=D(V)$ is \'etale, \cite[Theorem~0.2]{KL} gives a
family of Galois representations near $0$, framed as above. At
$s=\ell^m$ we have $\delta_{i,s}=z^{h'_i}\unr(\alpha'_i)$ with
\[
 h'_{\sigma,i}=h_{\sigma,i}+b(n-i)\ell^m,\qquad
 v_\ell(\alpha_i')=v_\ell(\alpha_i)-fb(n-i)\ell^m .
\]
Indeed $\operatorname{Nm}(u)^b\in1+\ell\Z_\ell$ on units,
$\sum_\sigma v_\ell(\sigma(\varpi))=f$ and the valuations of
$\delta_{i,s}(\varpi)$ are constant. The smooth ratios therefore
avoid $1,q,q^{-1}$ for large $m$, giving regularity. Since each
successive weight gap tends to infinity while all partial product
valuations at $\varpi$ stay fixed, \cite[(2.12), Lemma~2.10]{BHS2} gives
crystallinity and noncriticality.
\end{proof}

\subsection{Classicality at the limit}
For the upper triangular Borel $B$ of $\GL_n(K)$ with diagonal torus
$T$ and standard Iwahori $I$, use the shift of \cite[\S3.1]{BHS2}
\[
   \shift(\delta)_i=\delta_i\cdot\unr(q^{i-n})\,z^{i-1},\qquad
   \lambda_{\sigma,i}=h_{\sigma,i}+i-1 .
\]
Write $L(\lambda)$ for the algebraic representation of highest
weight $\lambda$. For products we use this notation factor by factor.

\begin{lem}\label{lem:class}
Let $\Pi$ be an admissible locally analytic representation of
$\prod_a\GL_n(K_a)$ and $(V_a,\delta_a)$ triangulated lifts as in
Lemma~\ref{lem:acc}\textup{(i)}. Suppose $\shift(\delta)$ occurs
in $J_B(\Pi)$ and every eigencharacter $\chi$ there satisfies
$(V_a,\shift^{-1}(\chi)_a)\in X^\square_{\mathrm{tri}}(\rb_a)$ for
all $a$. Then $\Hom_I(L(\lambda),\Pi)\ne0$.
\end{lem}

\begin{proof}
For every point $(V,\eta)$ of the trianguline variety we have
\begin{equation}\label{eq:ext}
 \Hom_{\varphi,\Gamma_K}\Bigl(\cR(\eta_1\cdots\eta_j),\
    \textstyle\bigwedge^jD(V)\Bigr)\ne0\qquad(1\le j<n).
\end{equation}
On the regular locus take the determinant of the $j$th step of
the triangulation. The condition is closed by upper semicontinuity
of $H^0$ for the twisted exterior power of the universal family
\cite[Theorems~2.2.17, 4.4.3, 4.4.5 and Construction~6.2.4]{KPX}.

By \cite[Proposition~3.4.9]{Em}, $\shift(\delta)$ gives a highest
weight vector $v$ of weight $\lambda$, fixed by the upper integral
unipotent subgroup $U_0$ and an eigenvector for the normalized
averaging operators $[t]$ of the contracting torus monoid.
Fix a factor and an embedding $\sigma$. For $Y=E_{j+1,j}$ put
$m=h_{\sigma,j}-h_{\sigma,j+1}=\lambda_{\sigma,j}-\lambda_{\sigma,j+1}+1$.
If $Y^mv\ne0$, \cite[Proposition~4.4.4]{Em} gives the Jacquet
character $\chi(t)=\shift(\delta)(t)\sigma(t_{j+1}/t_j)^m$.
By hypothesis \eqref{eq:ext} applies in this factor to
$\eta=\shift^{-1}(\chi)$, with $\eta_1\cdots\eta_j
=\delta_1\cdots\delta_j\,\sigma^{-m}$.

A nonzero map in \eqref{eq:ext} induces a nonzero map to some
graded piece of parameter $\prod_{i\in J}\delta_i$, $|J|=j$.
By \cite[Proposition~6.2.8(1)]{KPX} the smooth parts must agree.
Lemma~\ref{lem:acc}\textup{(i)} forces $J=\{1,\ldots,j\}$, but then
the target divided by the source is $\sigma^m$ and
$H^0(\cR(\sigma^m))=0$. Hence $Y^mv=0$ for every simple root.

By \cite[Proposition~1.1.6]{Em} we obtain a Lie algebra map
$a:L(\lambda)\to\Pi$ sending the highest weight vector $v_\lambda$
to $v$. Its orbit map is locally analytic with zero differential,
so its stabilizer is open. The integral torus $T_0$ fixes $a$, as
seen on $v_\lambda$. Write $I=U_0T_0\bar U_1$ with $\bar U_1$ lower
unipotent. Choose $t$ contracting $U_0$ so that $t^{-1}\bar U_1t$
fixes $a$. The $I$-average of $t\cdot a$ is then its $U_0$-average.
On $v_\lambda$ this gives $\lambda(t)^{-1}[t]v\ne0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

For $n=1$ use class field theory. For $n\ge2$ apply
Lemma~\ref{lem:red} and retain the notation and level of
Section~\ref{sec:cris}. Proposition~\ref{prop:cris} gives a new
automorphic lift $r'$ with multiplier $\nu$, crystalline above
$\ell$ and hence potentially diagonalizable by
\cite[Theorem~1.1]{DF}.

\subsection{The patched module}

Let $\bar R_{\tilde v}$ be the maximal reduced $\ell$-torsion free
quotient of the framed lifting ring at $\tilde v$. Take the unframed
global deformation ring $R_{\rb,S}$ of
\cite[\S3.2, before Th\'eor\`eme~3.5]{BHS1} with multiplier $\nu$,
ramification allowed only at $S$ and local conditions $\bar R_{\tilde v}$.
The residual pairings for $r,r'$ agree up to scalar, so both lift
the same residual $\cG_n$-representation after extending coefficients
\cite[\S2.1]{BLGGT}. Maps to rings of integers kill nilpotents and
$\ell$-torsion, so both satisfy the local conditions.

We apply \cite[Th\'eor\`eme~3.5]{BHS1} with the corrections of
\cite[\S\S3.2 and~6]{BHS2}. Here $\fm$ is non-Eisenstein,
$F/F^+$ is unramified at finite places, $G$ is quasi-split there
and the level is hyperspecial at inert places. We have adequacy,
$\ell>2$ and $\zeta_\ell\notin F$ as in \cite[Remark~1.1]{BHS3}.
Taking $T=S$ in \cite[Proposition~7.1]{Tho17} leaves no tangent
space conditions at $S\setminus T$. Put
\[
  G_\ell=\prod_{v\mid\ell}\GL_n(F_{\tilde v}),\qquad
  R_\infty=\Bigl(\widehat\bigotimes_{v\in S}\bar R_{\tilde v}\Bigr)
              [[x_1,\ldots,x_g]].
\]
Patching gives a power series ring $S_\infty$ over $\cO$, a local
map $S_\infty\to R_\infty$ and a unitary $R_\infty$-admissible
Banach representation $\Pi_\infty$ of $G_\ell$. The compact dual $M_\infty$
of its stable unit ball is finite projective over $S_\infty[[\cK]]$.
For the augmentation ideal $\fa$ of $S_\infty$ there are compatible maps
\begin{equation}\label{eq:patch}
   R_\infty/\fa R_\infty\twoheadrightarrow R_{\rb,S},
   \qquad
   \Pi_\infty[\fa]\simeq A .
\end{equation}
Write $\fX_\infty=(\Spf R_\infty)^{\mathrm{rig}}=\fX_\ell\times Z$,
where $\fX_\ell$ is the product above $\ell$ and $Z=\fX^\ell\times\bU^g$
is the product of the remaining local factors and an open polydisc.
By \cite[Th\'eor\`eme~3.21]{BHS1} and \cite[(3.10)--(3.12)]{BHS2}
the patched eigenvariety $X_p(\rb)$ is a closed union of components of
\[
  \shift\Bigl(\prod_{v\mid\ell}X^\square_{\mathrm{tri}}(\rb_{\tilde v})\Bigr)
                 \times Z .
\]
For $y\in\fX_\infty$ with maximal ideal $\fm_y$ in $R_\infty[1/\ell]$,
put $\Pi_y=\Pi_\infty[\fm_y]$. By \cite[Proposition~3.7]{BHS1},
$(y,\chi)\in X_p(\rb)$ if and only if $\chi$ occurs in
$J_B(\Pi_y^{\mathrm{an}})$. Here we extend scalars to the residue
field, through which $R_\infty$ acts, so analyticity for $G_\ell$
suffices.

Let $\cI\subset\cK$ be the product of the standard Iwahori subgroups.
For strictly decreasing labelled weights $h$ at the places
$\tilde v\mid\ell$, put $\lambda_{\sigma,i}=h_{\sigma,i}+i-1$.
For an automorphic weight $a$ in \cite[Theorem~2.1.1(3)]{BLGGT}
our sign convention gives $h_{\sigma,i}=-a_{\sigma,n+1-i}-(i-1)$,
so $\lambda$ is the highest weight of the dual algebraic
representation in \cite[(3.6)--(3.7)]{BHS2}. For $H=\cK$ or $\cI$
and a stable lattice $L^\circ\subset L(\lambda)$, evaluation gives
\[
  M_H(h):=\Hom_H(L(\lambda),\Pi_\infty)'
    \simeq\bigl(L^\circ\widehat\otimes_{\cO[[H]]}M_\infty\bigr)[1/\ell],
\]
where the prime denotes the continuous dual and $x\cdot u=u^{-1}x$.
It is finite projective over $S_\infty[1/\ell]$ since $H$ has finite
index in $\cK$, and finite over $R_\infty[1/\ell]$. Its support is
closed and satisfies
\begin{equation}\label{eq:support}
 y\in\operatorname{Supp}M_H(h)
 \quad\Longleftrightarrow\quad
 \Hom_H(L(\lambda),\Pi_y)\ne0 .
\end{equation}
Indeed the dual of the fibre is the subspace killed by $\fm_y$ in
the space of maps, by \cite[(3.3)]{BHS1} and evaluation.

\subsection{Crystalline components}

Write $\fX_\ell^{h,\mathrm{cr}}$ and $\fX_\ell^{h,\mathrm{st}}$ for
the products of the framed crystalline and semistable lifting spaces
of weights $h$. We first prove
\begin{equation}\label{eq:crystalline}
 \operatorname{Supp}M_\cK(h)=\fX_\ell^{h,\mathrm{cr}}\times Z .
\end{equation}
In \cite[proof of Theorem~3.9]{BHS2} our $M_\cK(h)$ is
$\Pi_\infty(\lambda)'$. The argument there, following the proof
of \cite[Lemma~4.17(2)]{CEG}, shows that its support is a union
of components of the right hand side. It suffices to meet each
component away from the others.

Choose a geometric component of each local factor, enlarging $E$
as in \cite[\S2.1]{BHS1}. We specify the local conditions for
\cite[Theorem~5.2.1]{BG}. At $v\mid\ell$ the chosen crystalline
component is a component for trivial inertial type with monodromy
allowed \cite[paragraph preceding Theorem~3.3.7]{BG}. It is
potentially diagonalizable by \cite[Theorem~1.1]{DF}. At
$v\nmid\ell$ choose a point on the desired component and on no
other. Prescribe its inertial type and any component of the
corresponding lifting space through the point. Its image is
irreducible and contains the point, hence lies in the chosen
component of the unrestricted space.

Apply \cite[Theorem~5.2.1]{BG} with $F'=F$, multiplier $\nu$ and
$S$ enlarged by the infinite places. The finite places in $S$ split, so
the local polarized problems are the framed $\GL_n$ problems at
$\tilde v$. We have $\nu(c_v)=-1$ at every real place, giving
the discrete series and oddness conditions of \cite[\S5.1]{BG}.
Moreover $\ell\nmid 2n$, $\zeta_\ell\notin F$, and adequacy implies
the required absolute irreducibility. The lift $r'$ is potentially
diagonalizably automorphic with multiplier $\nu$. We obtain an
automorphic lift on the chosen components, unramified outside $S$.
Changing frames preserves components by \cite[Lemma~3.4.1]{BG}.

Since the lift is crystalline above $\ell$, its automorphic
representation is unramified there by \cite[Theorem~1.1]{Car}.
By Section~\ref{sec:cris} it descends at level $U^\ell\cK$.
Thus \eqref{eq:patch}, \eqref{eq:support} and
\cite[(3.6)--(3.7)]{BHS2} give a point of the support on the
chosen product. It lies on no other component. Indeed the
crystalline spaces are smooth by \cite[Theorem~3.3.7]{BG}. Away
from $\ell$ the local factors of a cuspidal representation are
generic, so the point is smooth by \cite[Lemma~1.3.2(1)]{BLGGT}.
This proves \eqref{eq:crystalline}.

\subsection{Specialization at Iwahori level}

Equality \eqref{eq:crystalline} for every $h$ gives
\cite[Conjecture~3.25]{BHS1}. By \cite[Proposition~3.27]{BHS1}
every crystalline point of the regular trianguline locus occurs,
after applying $\shift$, in $X_p(\rb)$ with every $z\in Z$.
We claim that
\[
  \fX_\ell^{h,\mathrm{st}}\times Z\subseteq\operatorname{Supp}M_\cI(h).
\]
Fix $h$ and $z$. By Lemma~\ref{lem:acc} and closedness of the support,
it suffices to treat $y=((V_{\tilde v})_{v\mid\ell},z)$ where the
$V_{\tilde v}$ are disc centres as in that lemma. Write $\delta$ for
the tuple of their parameters.

Now vary the weights by taking $s=\ell^m$ on every disc. For large
$m$ the shifted points with coordinate $z$ lie in $X_p(\rb)$ by
the crystalline assertion. Closedness gives
$(y,\shift(\delta))\in X_p(\rb)$. Every Jacquet eigencharacter of
$\Pi_y^{\mathrm{an}}$ lies over $y$ on this eigenvariety, hence
satisfies the trianguline condition of Lemma~\ref{lem:class}.
That lemma gives $\Hom_\cI(L(\lambda),\Pi_y)\ne0$, proving the
claim by \eqref{eq:support}.

Apply it to the point $x$ above $\fa$ defined by $r$ via
\eqref{eq:patch}, with $h$ the weights of $r$. Semistability gives
a nonzero $\cI$-map from $L(\lambda)$ to $\Pi_x\subseteq A$.
By \cite[(3.6)--(3.7)]{BHS2} we obtain an automorphic representation
of $G$ with the Hecke eigenvalues of $r$ at split places outside $S$.
Its base change is cuspidal by Section~\ref{sec:cris} and has Galois
representation $r$ by Chebotarev. This proves automorphy with
multiplier $\nu$, as required by Lemma~\ref{lem:red}.\qed

\section{Consequences}\label{sec:two}

\begin{proof}[Proof of Corollary~\ref{cor:two}]
The determinant pairing polarizes $\rho$, and the central character
of $f$ gives the automorphic pair $(\rho_f,\det\rho_f)$ lifting
$(\bar\rho,\det\bar\rho)$. Since $\zeta_\ell\notin F$,
Theorem~\ref{thm:main} applies.

In the convention of Section~\ref{sec:local}, let
$h_{\sigma,1}>h_{\sigma,2}$ be the weights of $\rho$.
Their sum is independent of $\sigma$ since $\det\rho$ is an algebraic
character of a totally real field. Thus
$k_\sigma=1+h_{\sigma,1}-h_{\sigma,2}$ are at least two and have
the same parity. Up to an integral Tate twist, $\rho$ comes from
a cuspidal Hilbert eigenform of these weights.
\end{proof}

\begin{rem}\label{rem:two}
Suppose that $\bar\rho|_{G_{F(\zeta_\ell)}}$ is absolutely
irreducible. By \cite[Proposition~A.2.1]{BLGG},
the adequacy hypothesis of Corollary~\ref{cor:two} fails precisely
when $\ell\in\{3,5\}$ and the projective image of this restriction
is conjugate to $\mathrm{PSL}_2(\F_\ell)$.

At a semistable place above $\ell$ with nonzero monodromy there
is a single Jordan block. The formula for $\psi_2$ in
Lemma~\ref{lem:acc} determines the variation of the ratio
$z^{h_1-h_2}|z|_K$ from its restriction to units.
\end{rem}

\begin{rem}
Over a totally real field Theorem~\ref{thm:main} applies, under its
stated hypotheses, to symplectic similitudes with totally odd
multiplier and orthogonal similitudes with totally even multiplier.
In particular, for $\mathrm{GSp}_4$ over $\Q$ with multiplier
$\eps_\ell^{-3}$, neither the given representation nor the
automorphic lift of its reduction need be potentially crystalline
at $\ell$. The conclusion is automorphy on $\GL_4$.
\end{rem}

\subsection*{AI disclosure}
ChatGPT (OpenAI) was used to examine the mathematical arguments,
explore simplifications, check references and assist with the exposition.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Luis V. Dieulefait}\\
Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona,
08007 Barcelona, Spain, and Centre de Recerca Matem\`atica (CRM),
08193 Bellaterra, Spain\\
\href{mailto:ldieulefait@ub.edu}{\texttt{ldieulefait@ub.edu}}

\medskip
\textsc{Nuno Freitas}\\
Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain\\
\href{mailto:nuno.freitas@icmat.es}{\texttt{nuno.freitas@icmat.es}}
\end{minipage}
\end{document}